\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{navy}{HTML}{123D62}
\definecolor{teal}{HTML}{006556}
\definecolor{earth}{HTML}{9E481C}
\usepackage[colorlinks,allcolors=navy]{hyperref}
\hypersetup{pdftitle={A Sharp Limit on Greedy Reconstruction from Choice Frequencies},
 pdfauthor={Ryan Saklad}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\D}{\mathcal D}
\newcommand{\GG}{\mathcal G}
\newcommand{\FF}{\mathcal F}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\title{A Sharp Limit on Greedy Reconstruction\\from Choice Frequencies}
\author{Ryan Saklad}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In a finite random utility model, one strict ranking governs a person's choices across menus. Suppose the choice frequencies on every menu are known multiples of $1/q$, for an integer $q\ge2$. We ask how two restrictions on the set of fitting ranking laws affect predictions about one person. One uses $q$ equally weighted people. The other builds a law greedily, giving each successive ranking the largest probability that the remaining frequencies allow.
Both rules always fit the data. Under either rule the maximum probability of a joint event can fall from $1$ to $1/q$, and no event loses more. We characterize the laws at total variation distance $1-1/q$ from mixtures of either kind of fit. Such laws require at least $2q$ rankings and $q+4$ alternatives. At minimum support $2q$, at least $2q+2$ alternatives are necessary and fewer than $18q$ suffice. For $q=2$ the minimum is six alternatives. For a conjunction of specified winners, a population of size $q$ can attain each end of the feasible probability interval. Even the best greedy fit can fall short, attaining $7/16$ when $8/16$ is possible.
\end{abstract}

\section{What would one person choose five times?}
Consider five pairs of alternatives. Everyone ranks all members of
an earlier pair above both members of any later one. Within each
pair write $0$ or $1$ for the preferred alternative. Suppose the
population consists of six equally frequent types,
\[
 00000,\quad11100,\quad01110,\quad00111,\quad10011,\quad11001.
\]
Each pair splits evenly. This determines choice shares on \emph{every}
menu since only the earliest pair represented matters.

Two equally weighted people with answers $00000$ and $11111$ reproduce
all these shares. In any two-person fit the strings must be complementary.
At most one can contain exactly zero or exactly three ones. In the original
population all six types pass this test. Its probability can therefore be
one, yet no two-person fit or mixture of such fits gives it more than $1/2$.
A similar ambiguity arises for three fair bits, any two of them
independent, whose sum is always even or always odd
\cite[Example~82]{saklad}. No record of two of the bits tells the two laws
apart. Here the fixed order of the pairs preserves every menu share.

We call the answers \emph{linked} when they come from one person. The frequencies for different menus need not have been measured on the same people. If we know the population consists of two equally weighted people, the two-person bound is correct. Here we ask what happens when the only reason to impose that population size is that it suffices to reproduce the data.

A related restriction arises from the way we reconstruct a ranking law. Fiorini's flow representation \cite{fiorini} of Falmagne's theorem \cite{falmagne} gives a simple procedure. Choose any ranking consistent with the remaining positive flow, give it as much probability as possible, then repeat. Turansick \cite[pp.~16--17 of arXiv v5]{turansick} observed that every such law is an extreme point of the set of feasible laws and asked whether varying the path order produces every extreme point. Caradonna and Turansick \cite[Online Appendix~C.2, Proposition~3]{caradonna} show that some extreme points are missed. They call the procedure an \emph{ordered path decomposition}.

How large an error can this omission cause? For frequencies on the $1/q$ grid the largest drop in the upper probability of a linked event is $1-1/q$. The same examples attain this loss even if we allow \emph{every} population of $q$ equally weighted people. A pairwise condition on the rankings characterizes equality for both restrictions. The difficulty in realizing it is that every menu share must be preserved. We show how a round-robin schedule achieves this with the fewest possible rankings, and how overlapping binary words reduce the number of alternatives to linear order in $q$.

The shape of the event matters. A shopper may have to prefer $a$ to $b$ and also choose $c$ from a larger assortment. For any list of such requirements, two maximum-flow problems of Zheng, Ma and Kingsford \cite{zheng} give the probability bounds. We construct a $q$-person fit at each endpoint and show that greedy reconstruction can still fall short.

\section{Rankings, flows and two reconstruction rules}\label{sec:flows}
Let $X$ be a finite nonempty set of $n$ alternatives and $\mathcal R$ its strict rankings. A ranking $r$ chooses its highest member $c_r(M)$ of every nonempty $M\subseteq X$. For a table $p$ of choice probabilities, the \emph{identified set} of ranking laws is
\[
 \FF(p)=\left\{\mu\in\Delta(\mathcal R)\ \middle|\
      \mu\{r:c_r(M)=i\}=p(i\mid M)\ \text{for every }M\ne\varnothing,\ i\in M\right\}.
\]
Assume $\FF(p)$ is nonempty. Fix an integer $q\ge 2$ with $q p(i\mid M)$ integral throughout. We do not require the least such $q$.

In the probability flow diagram, a path from $X$ to $\varnothing$ deletes one alternative at a time, from best to worst. The edge $e=(A,i)$ deletes $i\in A$ from the remaining set $A$. Write $r\ni e$ when the path of $r$ traverses $e$. Under a law $\mu$ the \emph{load} of $e$ is $b(A,i)=\sum_{r\ni e}\mu(r)$. These probabilities are the Block--Marschak polynomials of the choice table \cite{block,falmagne,fiorini,barbera}. For empirical laws they are also the normalized sufficient statistics in Csiszár's $L$-decomposable model \cite[(6)]{csiszar}.

\begin{lem}[Deletion loads]\label{lem:flow}
All laws in $\FF(p)$ have the same edge loads $b$. Conversely any decomposition of $b$ into weighted paths gives a law in $\FF(p)$. The scaled loads $q b$ are integers.
\end{lem}
\begin{proof}
A ranking chooses $i$ from $M$ exactly when the remaining set just before deleting $i$ contains $M$. Hence
\begin{equation}\label{eq:sum}
 p(i\mid M)=\sum_{A\supseteq M} b(A,i),\qquad i\in M .
\end{equation}
Descending over the sets containing $i$ recovers $b(M,i)$ by subtracting larger-set terms. This proves uniqueness and integrality after scaling. Conversely, nonnegative path weights with loads $b$ sum to the outflow from $X$, namely $\sum_i b(X,i)=\sum_i p(i\mid X)=1$. Equation~\eqref{eq:sum} then recovers $p$.
\end{proof}

Let $\D_q(p)$ consist of all laws in $\FF(p)$ of the form $q^{-1}\sum_{j=1}^q\delta_{r_j}$, allowing repetitions. We call these \emph{empirical} fits. Let $\GG(p)$ be the set of ordered path decompositions of $b$, viewed as laws. At each step choose any full path with positive remaining loads. Assign it the least of those loads, its \emph{bottleneck}, and subtract this amount from every edge of the path. At each internal vertex inflow still equals outflow, so a positive full path exists whenever flow remains. Every subtraction zeros an edge, so this terminates. An edge used up once stays at zero. Thus any sequence of choices extends to a fixed ordering of all paths, with unused paths last. Conversely scanning any ordering and skipping zero bottlenecks gives such a sequence.

Each amount removed is a positive multiple of $1/q$, so
\begin{equation}\label{eq:inclusions}
 \varnothing\ne\GG(p)\ \subseteq\ \D_q(p)\ \subseteq\ \FF(p).
\end{equation}
The empirical existence assertion also follows directly from integral flow decomposition. One can instead subtract just $1/q$ at a time and change paths whenever desired. Zero shares cause no difficulty. If $q=1$, deterministic pairwise reports force a unique ranking.

Write $G(p)=\conv\GG(p)$ and $H_q(p)=\conv\D_q(p)$ for the two convex hulls. Their members are mixtures of fits, obtained by randomizing the reconstruction. For either hull $C$ put
\[
 d(\mu,C)=\min_{\nu\in C}\TV(\mu,\nu),\quad
 \TV(\mu,\nu)=\max_{S\subseteq\mathcal R}|\mu(S)-\nu(S)|
       =1-\sum_{r\in\mathcal R}\min\{\mu(r),\nu(r)\}.
\]
The last identity follows by summing the positive part of $\mu-\nu$. The distance has a payoff interpretation. If $C=\conv\mathcal A$ for either finite set of fits, then
\[
 d(\mu,C)=\max_{0\le u\le1}\left(\E_\mu u-\max_{\nu\in\mathcal A}\E_\nu u\right).
\]
Indeed, play the finite game with events $S$ against fits $\nu\in\mathcal A$ and payoff $\mu(S)-\nu(S)$. Maximizing against a fixed mixture of fits gives total variation, since we may complement $S$. Mixtures of indicators give exactly the cube $0\le u\le1$. The identity follows by minimax \cite{minimax}.

\section{The sharp loss and all equality cases}\label{sec:bound}
Call an edge \emph{unit} if it has load exactly $1/q$. The following condition depends on $q$, on the table through its edge loads, and on a law $\mu$ through its support $S=\supp\mu$.
\begin{equation*}\tag{U}\label{eq:unit}
 \text{Each pair } r,s\in S \text{ shares a unit edge, even when } r=s.
\end{equation*}
For $|S|\ge2$ the condition on equal pairs follows from the other pairs. Including it rules out a point mass.

\begin{thm}[Approximation and equality]\label{thm:main}
For every $\mu\in\FF(p)$ there exists $g\in G(p)$ with $g(r)\ge\mu(r)/q$ for all $r$. In particular,
\begin{equation}\label{eq:sharp}
       d(\mu,H_q(p)) \le d(\mu,G(p)) \le 1-1/q .
\end{equation}
Either distance equals $1-1/q$ exactly when \eqref{eq:unit} holds. In that case the event $S$ itself has probability at most $1/q$ under every empirical fit.
\end{thm}
\begin{proof}
For $r\in S$ the path of $r$ is positive. Choose it first \cite[footnote~7]{turansick}, complete the greedy procedure arbitrarily, and call the resulting law $g_r$. Its mass at $r$ is at least $1/q$. The mixture
\[
           g=\sum_{r\in S}\mu(r)g_r
\]
has the claimed lower bounds on every coordinate. The sum of the minima of the masses of $g$ and $\mu$ is therefore at least $1/q$. This proves \eqref{eq:sharp} by \eqref{eq:inclusions}.

If \eqref{eq:unit} holds, two respondents in $S$ would overload their common unit edge. This argument includes two copies of the same ranking. Thus every empirical fit and every mixture of them assigns $S$ probability at most $1/q$. Since $\mu(S)=1$, both distances attain the bound.

Conversely, suppose $r,s\in S$ have no unit edge in common. Start with $r$. If the bottleneck is greater than $1/q$, then $g_r(S)>1/q$. Otherwise precisely $1/q$ is removed. Each common edge then retains positive flow, since its original load was at least $2/q$. No other edge of $s$ was touched, so we may take $s$ next. Again $g_r(S)>1/q$. When $r=s$, only the first case can arise. With this choice of $g_r$ the mixture above has $g(S)>1/q$. Hence some $t\in S$ has $g(t)>\mu(t)/q$. Since $\mu(t)>\mu(t)/q$ as well, the sum of the minima exceeds $1/q$.
\end{proof}

The six types in Section~1 satisfy \eqref{eq:unit} for $q=2$. Any two strings agree somewhere, and the first deletion in that pair has load $1/2$. Thus the law is at distance $1/2$ from both hulls.

\begin{cor}[Payoffs]\label{cor:payoff}
For a nonnegative function $u$ on rankings, some single ordered path decomposition achieves at least $1/q$ of $\max_{\mu\in\FF(p)}\E_\mu u$. For $0\le u\le1$ its loss from this maximum is at most $1-1/q$.
\end{cor}
\begin{proof}
Compactness gives a maximizing law. Apply Theorem~\ref{thm:main} and take a fit worth at least the mixture average. For a maximum $m\le1$ the loss is at most $m(1-1/q)\le1-1/q$.
\end{proof}

Taking an event and its complement bounds the inward shift of either end of its probability interval by $1-1/q$. One mixture works for all nonnegative payoffs relative to a given law. The single greedy fit can depend on the payoff. Neither assertion recovers an unobserved law from $p$.

\paragraph{Other networks.}
Theorem~\ref{thm:main} and Corollary~\ref{cor:payoff} apply verbatim to decompositions of any unit flow on a finite acyclic network with one source, one sink and edge loads in multiples of $1/q$. Replace rankings by paths and fix the edge loads. After scaling by $q$, empirical fits are the integral decompositions. Thus for nonnegative path payoffs the fractional optimum is at most $q$ times the integral optimum. Theorem~\ref{thm:round} attains this ratio on ranking networks.

\begin{thm}[Size and rigidity]\label{thm:size}
Fix any integer $q\ge2$. Let $\mu$ be a ranking law satisfying \eqref{eq:unit} for edges of load $1/q$, and let $p$ be its induced table. The other loads need not lie on this grid. Then $|S|\ge 2q$ and $n\ge q+4$. If $|S|=2q$, then $n\ge 2q+2$, $\mu$ is uniform on $S$, and $\mu$ is the unique signed measure on $S$ with the given separate menu reports. In particular $\mu$ is an extreme point of $\FF(p)$.
\end{thm}
\begin{proof}
We count pairs, then use the order of deletions twice. The first and last two deletions limit the number of ways to cover all pairs. At minimum support, counting the sets reachable after three deletions gives a further restriction.

\emph{Support.} A point mass would have no unit edge. For each distinct pair $r,s$ in $S$, the common edge gives $\mu(r)+\mu(s)\le 1/q$. Summing over unordered pairs yields
\[
        |S|-1\le \binom{|S|}{2}/q.
\]
Equality at $|S|=2q$ forces all pair inequalities to be tight. There are at least three rankings, so the weights coincide. This count also holds on the general networks above.

\emph{Retaining enough edges.} Fix $r\in S$. Its unit edges cover all other rankings in $S$. Let $d$ be the least number of these edges needed to do so. Each carries mass $1/q-\mu(r)$ from the other rankings, so
\begin{equation}\label{eq:cover}
        1-\mu(r)\le d\bigl(1/q-\mu(r)\bigr).
\end{equation}
Thus $d>q$, since otherwise the right side is at most $1-q\mu(r)$. We have $n\ge3$ because $|S|\ge4$. For $n=3$ the middle edge determines the entire ranking, so at most two unit edges would suffice, contradicting $d>q$.

For $n\ge4$, keep just one of the first two edges of each path. Keep the first if it is unit and the second otherwise. Paths sharing their second edge also share their first, since the remaining set at step two determines the first deletion. Thus any pair sharing a unit edge in these two positions still shares one after the selection. At the other end the penultimate edge determines the last, so keep the last if it is unit and the penultimate otherwise. These two pairs of positions are disjoint. Keeping all intervening edges gives $q<d\le n-2$, hence $n\ge q+3$.

\emph{Excluding $q+3$ alternatives.} Suppose $n=q+3$. Each path retains $q+1$ edges, all necessarily unit since $d>q$. At each of the $q+1$ positions in the shortened paths, group paths by their retained edge. Each group is the full set of supported paths using that edge. Indeed, the decision to retain a second edge depends only on the first edge it determines, and likewise at the other end. We obtain $q+1$ partitions of $S$, each into $q$ cells of mass $1/q$. Every pair of rankings belongs to a common cell in at least one partition.

We claim that cells in different partitions intersect in mass $1/q^2$. Draw two rankings independently from $\mu$. Let $A_i$ be the event that they agree in partition $i$, and let $N$ count the agreements. Since $N\ge1$ and $\Pr(A_i)=1/q$,
\[
  \sum_{j\ne i}\Pr(A_i\cap A_j)
   = \E[\mathbf 1_{A_i}(N-1)]\le \E[N-1]=1/q .
\]
Each summand is the sum of the squares of the $q^2$ cell intersection masses for partitions $i,j$. Those masses sum to one, so each summand is at least $1/q^2$, as in the rendezvous bound of Chang, Liao and Lien \cite[Lemma~3]{rendezvous}. All $q$ summands must attain equality. Thus each intersection has mass $1/q^2$.

The intersection property also follows from F\"uredi's characterization of truncated projective planes \cite[Theorem~2.1, (2.2)]{furediPartitions}. Take the cells as vertices, one part per partition, and the lists of cells containing a ranking as hyperedges. Weight each distinct hyperedge by $q$ times its total probability. This intersecting hypergraph has a fractional matching of weight $q$ and a cover of size $q$ given by one part. In the resulting truncated projective plane, vertices in different parts share a line. For equal weights the intersection count also appears in Haemers's proof for resolvable coverings \cite[Theorem~1]{haemers}.

Since $n\ge5$, the third deletion is retained separately. Its edge specifies the unordered pair deleted before it. If some first-partition cell is defined by a second edge $(X\setminus\{i\},j)$, that cell fixes the pair $\{i,j\}$ and meets every third-edge cell. Otherwise the $q$ first-partition cells specify distinct first deletions. Every third-edge cell meets all of them, so its pair contains all $q$ alternatives. Then $q=2$ and the pair consists of those two alternatives. In either case the initial pair is fixed. Its two possible orders give at most two cells in the first partition, forcing $q=2$ and $n=5$.

At the other end an edge in position $n-2$ specifies the pair left after it. A cell defined by a penultimate edge fixes that pair and meets every cell of position $n-2$. Otherwise the two last deletions defining the final partition must both lie in every such pair. Thus the final pair is fixed too. For $n=5$ both pairs together determine the entire third edge, contradicting the existence of two third-edge cells. Hence $n\ge q+4$.

\emph{Counting triples at minimum support.} Let $|S|=2q$. Since the weights are all $1/(2q)$, exactly two supported paths use each unit edge. A fixed path needs a separate retained unit edge for each of its $2q-1$ partners, giving $n\ge2q+1$. Suppose equality holds. Then $q\ge3$ by the preceding bound. Every retained edge is unit and each pair of paths meets on exactly one retained edge. The resulting pairings form a one-factorization of the complete graph on $S$ \cite[after Lemma~2.4]{abw}.

Represent a vertex at depth $t$ by the set of the $t$ alternatives already deleted. Call it used if some supported path visits it. For $3\le t\le n-3$, both the incoming and outgoing edges at a used vertex are retained on every path through it. If there were only one used incoming edge, its two paths would have to share an outgoing edge as well, repeating a pair. Thus each such vertex has at least two distinct used predecessors and carries at least four paths. In particular, there are at most $\lfloor q/2\rfloor$ used triples at depth three.

Yet each used $t$-set in this range is the union of at least $t-2$ distinct used triples. This holds for $t=3$. For $t>3$ take two distinct used predecessors. Their union is the given set. The first is a union of at least $t-3$ used triples by induction. The second supplies at least one more, containing the alternative outside the first. At depth $n-3=2q-2$ this requires $2q-4>\lfloor q/2\rfloor$ triples, a contradiction. Hence $n\ge2q+2$.

\emph{Rigidity.} Recall that \eqref{eq:sum} and its inversion hold for signed weights too. Each unit edge through distinct $r,s\in S$ is used by precisely those two members of $S$. Thus the difference $z$ between any two signed measures on $S$ with the given reports satisfies $z(r)+z(s)=0$ for every pair. Three indices suffice to force each weight to vanish. Finally, any proper convex decomposition of $\mu$ into probability laws preserves the support restriction on both components. Uniqueness rules this out. This gives explicit equations for the support-independence criterion of Caradonna and Turansick \cite[Theorem~11]{caradonna}, based on Winkler \cite{winkler}. See also the ranking version \cite[Theorem~3]{restrictions}.
\end{proof}

\section{Extremal laws for every denominator}\label{sec:round}
With a fixed priority order on blocks, the choice from any menu depends only on the ranking within its highest represented block. We want each pair of types to agree on an answer of probability $1/q$. A round-robin schedule does precisely this.

\begin{thm}[A linked event on disjoint menus]\label{thm:round}
For every $q\ge2$ there is a table on $q(2q-1)$ alternatives with least denominator $q$ and a law $\mu\in\FF(p)$ supported on exactly $2q$ rankings satisfying \eqref{eq:unit}. There is an event $E$, readable from the winners of $2q-1$ disjoint menus of size $q$, such that
\[
    \mu(E)=1,\qquad
    \max_{g\in\GG(p)}g(E)=\max_{\nu\in\D_q(p)}\nu(E)=1/q .
\]
Consequently both constants in Corollary~\ref{cor:payoff} are sharp even for event indicators.
\end{thm}
\begin{proof}
Use the classical cyclic one-factorization of the complete graph on $2q$ vertices \cite[Algorithm~1]{schedule}. Its vertices are $\{\infty\}\cup\mathbb Z/(2q-1)$. In round $a$ the pairs are
\[
     \{\infty,a\}, \qquad \{a-j,a+j\}\quad(1\le j\le q-1).
\]
Each vertex participates exactly once in the round. Every pair of finite vertices meets in the unique round given by their midpoint, since $2$ is invertible modulo $2q-1$. Zhang et al.\ use the same pairings for channel rendezvous \cite[Algorithm~1]{etch}, with slot $2a$ modulo $2q-1$. Aharoni, Bar\'at and Wanless describe the corresponding intersecting multipartite hypergraphs \cite[after Lemma~2.4]{abw}.

Take one block of alternatives per round. Each of the $q$ alternatives in a block names a pair in that round. Put the blocks in a common priority order, with every member of a higher block above every member of a lower block. For each vertex $v$, form a ranking $r_v$ whose favorite in each block is the pair containing $v$. Inside each block, swap this favorite into first place in a common baseline order. The whole within-block order is determined by the favorite.

Choose $v$ uniformly. Two distinct vertices have the same favorite in exactly one round, so the $2q$ rankings are distinct. Each favorite has probability $1/q$. A menu sees only the highest block it meets, where its winner depends on a uniform choice among $q$ favorites. This proves the full grid assertion, with least denominator witnessed by any full block. At the start of each block the remaining set is the same on every path. Deleting a particular favorite there has load $1/q$ and pairs up exactly the corresponding two vertices. This proves \eqref{eq:unit}.

Let $E$ mean that the selected pairs have a common vertex across the rounds. Every $r_v$ passes. In a matching empirical fit every possible favorite in each block must occur exactly once. Two passing respondents would repeat a favorite in the round where their vertices meet, or in every round if the vertices coincide. Thus at most one passes. This argument allows the respondents to rank alternatives in any way consistent with the reports. Corollary~\ref{cor:payoff} supplies a greedy fit attaining $1/q$. For a direct empirical construction, label the alternatives in each block by $0,\dots,q-1$, with label $0$ always the pair containing $\infty$. Give respondent $j$ favorite $j$ in every block, using the same priority and swap rules. All menu reports agree and respondent $0$ passes.
\end{proof}

By Theorem~\ref{thm:size} this law is an extreme point, yet no ordered decomposition can produce it. For $q=2$ it uses four rankings on six alternatives. Six is the least number of alternatives permitting the full loss at $q=2$, by Theorems~\ref{thm:main} and~\ref{thm:size}. For general $q$, one can find each favorite by comparing the current winner to the next alternative until one survives. Thus binary questions suffice for the linked test. The table being matched is still complete.

\section{A linear number of alternatives suffices}\label{sec:linear}
The preceding design uses a fresh block of $q$ alternatives for each of $2q-1$ rounds. A deletion path can instead retain information in the identities of the remaining alternatives. By updating one bit at a time, we can reuse most of the information from one round in the next.

\begin{thm}[Linear size]\label{thm:linear}
For each $q\ge2$ some table on fewer than $18q$ alternatives has a representing law on $2q$ rankings at distance exactly $1-1/q$ from both $G(p)$ and $H_q(p)$. Thus the least number of alternatives permitting the sharp loss grows linearly in $q$.
\end{thm}

\begin{proof}
We seek $2q$ paths such that every edge is used an even number of times and every pair of paths shares an edge used by precisely those two. With the uniform law these properties imply the grid condition and \eqref{eq:unit}. Whenever \eqref{eq:unit} holds, any denominator $k$ of the table makes $k/q$ an integer by Lemma~\ref{lem:flow}. Thus $q$ is least here.

\paragraph{A binary schedule.}
Write $m=\lfloor\log_2 q\rfloor$, $d=m+1$, $M=2^d$ and $T=M-1$. First work with $M$ participants. We use standard facts about maximal-length shift-register sequences \cite[Chapter~10]{register} and give the short argument. Label the participants by $x\in\F_M$. Choose a generator $\alpha$ of $\F_M^\times$ and a nonzero binary linear functional $L$ on $\F_M$. Set
\[
                b_j(x)=L(\alpha^j x),\qquad j=0,1,\ldots .
\]
Every $d$ consecutive forms are linearly independent. Indeed, $\alpha$ generates the field and therefore has degree $d$ over $\F_2$. Consecutive runs of $d$ powers form bases, and the map $y\mapsto [x\mapsto L(yx)]$ is injective by invertibility of multiplication by nonzero $y$.

Each $m$-bit window has two participants per word. The kernel of the first window is a line $\{0,h\}$. The window starting at $j$ has kernel $\{0,\alpha^{-j}h\}$. As $j$ runs from $0$ to $T-1$, the nonzero differences run through the whole multiplicative group. Every pair therefore has the same word in one window. The matchings are the familiar coloring by binary differences, used by Maamoun and Meyniel \cite{maamoun} and described by Keevash et al.\ \cite[after Problem~2.4]{keevash}.

\paragraph{Encoding a window by a remaining set.}
Create one pair of alternatives per bit, $T+m-1$ pairs in all. To \emph{open} a pair, delete the member named by the bit. To \emph{close} it, delete the remaining member. Open the first $m$ pairs. Close the oldest open pair and open a new one, repeating until all bits have been opened. Finally close the remaining pairs from oldest to newest. For $m=1$ this simply opens and closes three pairs in succession.

Immediately before each of the first $T$ closings, the remaining set records exactly the current $m$-bit word. Pairs already closed are absent, those still to be opened are intact, and each open pair has one member left. Thus a closing edge at that stage is shared by precisely the two participants with that word. Every edge has even multiplicity. At a closing the remaining set and deletion are determined by the open bits. At an opening they are determined by the previously open bits together with the new bit. In either case these are at most $m$ consecutive bits, so each possible edge is used by a union of two-element window classes.

\paragraph{Arbitrary population sizes.}
We have $M\le2q<2M$. Divide the $2q$ participants into groups of size at most $M/2$. Use three groups if $2q\le 3M/2$ and four otherwise. For each pair of groups, extend its union to a set $U$ of exactly $M$ participants. Every two participants belong to at least one such $U$, even if they are in the same group. Give each $U$ its own block and concatenate the blocks in a fixed order.

In each block add a sentinel pair. Members of $U$ open it one way and then use the binary schedule above. All outsiders open it the opposite way and use one common bit string. Everyone closes the sentinel last. The two classes use disjoint interior edges because a different sentinel remains. The number of outsiders is even, so every interior edge still has even multiplicity. The two classes also have even sizes at the sentinel steps. The two-user edge for any pair in $U$ therefore remains a two-user edge in the full construction.

The participants have distinct rankings. Indeed, inside a block containing a given pair, agreement on all bits would include agreement on $d$ consecutive bits. Those bits identify the participant. Each block uses
\[
     2(T+m)=2(M+m-1)\le 9M/4
\]
alternatives. Indeed, $m-1\le 2^{m-2}=M/8$ holds for $m=1,2$ and follows by induction since $m\le 2(m-1)$ for $m\ge2$. With three groups we use three blocks, hence at most $27M/4\le27q/2$ alternatives. With four groups we have $M<4q/3$, so the six blocks use at most $27M/2<18q$ alternatives. The conclusion follows from Theorems~\ref{thm:main} and~\ref{thm:size}.
\end{proof}

Our bounds determine the order of growth. The only exact minimum we establish here is for $q=2$, and we have not tried to optimize the constant $18$. For the separating event in Theorem~\ref{thm:linear} we can test membership in the support from a full ranking. The event in Theorem~\ref{thm:round} needs only the favorite in each block.

\section{Which joint predictions have empirical endpoints?}\label{sec:conjunction}
Suppose the question asks whether $a$ wins $M$ and $b$ wins $N$ for one person. A list of such requirements amounts to a list of pairwise comparisons. A ranking satisfies it exactly when its path avoids specified edges. In fact $i$ wins $M$ if and only if the path never deletes a $j\in M\setminus\{i\}$ from a remaining set containing $M$. This works for inconsistent lists too. A requested winner outside its menu gives the empty event.

Turansick \cite[paragraph before Proposition~1 and footnote~9]{structured} calls the resulting classes of rankings \emph{path complete}. His Theorem~5$^{*}$ gives sharp bounds on the mass of a general submodel.

Read paths from worst to best, so $(A,i)$ goes from $A\setminus\{i\}$ to $A$, with source $s=\varnothing$ and sink $t=X$. This convention picks the end from which we search for a first forbidden edge. Either direction gives the same rankings and forbidden edges. Give each edge integer capacity $q b(A,i)$.

The flow formulas below are the OR-Quant bounds of Zheng, Ma and Kingsford \cite[Definition~6 and Theorems~3--4]{zheng}. Their objective is the total weight $Q$ of paths meeting at least one marked edge in a decomposition of $q b$. Marking the forbidden edges makes the probability of avoiding them $1-Q/q$. We give the integral argument to exhibit a population of size $q$ at each endpoint.

\begin{thm}[Integral endpoints]\label{thm:conjunction}
Let $C$ be the event of avoiding a prescribed set of forbidden edges. Let $U$ be the maximum $s$--$t$ flow after deleting these edges. For $L$, instead redirect the head of each forbidden edge to a new common sink $z$, retain its capacity, and maximize the $s$--$z$ flow. In this second network $t$ is an ordinary vertex with no exits. Then
\[
  \min_{\mu\in\FF(p)}\mu(C)=1-L/q,\qquad
  \max_{\mu\in\FF(p)}\mu(C)=U/q .
\]
Each endpoint has a possibly different witness in $\D_q(p)$.
\end{thm}
\begin{proof}
For the upper bound, sum the paths of $C$ in any feasible law with their weights multiplied by $q$. This gives a flow in the first network. Conversely choose an integral maximum flow, available by the integral flow theorem \cite[pp.~211--212]{algorithm}. Its paths all belong to $C$. Subtraction from the original scaled loads gives a nonnegative integral flow on the original graph. Decomposing both flows proves attainment.

For the lower bound, take the paths outside $C$ instead and stop each at its first forbidden edge. Their scaled weights give a flow to $z$, showing that $q\mu(C^{\mathrm c})\le L$. Parallel arcs to $z$ may be merged and their integral flow split among them up to their individual integer capacities. Take an integral optimum and decompose it into $L$ unit prefixes. Restore the last edge of each prefix to its original head, and subtract these prefixes from the original capacities. The remaining nonnegative edge counts route $q-L$ units from $s$ and one from each restored head to $t$, counting repetitions. A unit restored at $t$ already meets its demand.

To complete the prefixes, start at any vertex other than $t$ with positive residual supply, follow positive residual arcs to $t$, then subtract the unit path. Balance prevents a premature stop. A prefix already ending at $t$ needs an empty suffix. Once all supplies have been used, any remaining flow would be a circulation in an acyclic graph, hence zero. This yields $q$ full paths with at least $L$ failures. The first part of the argument bounds their number of failures by $L$.
\end{proof}

For a single prescribed ranking, also a case of AND-Quant \cite[Definition~1]{zheng}, the upper bound is its least edge load. For the lower bound, subtract the throughflows at its internal vertices from the sum of its edge loads and take the positive part. The throughflow is the total outgoing load. On the positive-load subgraph this lower bound is the excess-flow criterion of Khan et al.\ \cite[Remark~1 and Theorem~1]{khan}, since a complete path can occur as a subpath only of itself. A zero-load edge forces probability zero. In that case the excess is nonpositive since each other edge load is bounded by the throughflow at its endpoint toward the zero-load edge. Theorem~\ref{thm:conjunction} addresses events comprising many complete rankings. The linked event of Theorem~\ref{thm:round} is a \emph{union} of conjunctions, one for each possible common vertex.

\subsection{An empirical optimum that greedy stripping misses}\label{sec:miss}
A path in an optimal integral decomposition might need to be assigned \emph{less} than its bottleneck. The example below forces every ranking in an optimal law to have at most one unit of mass, while every possible first path has a bottleneck of at least two units.

\begin{prop}\label{prop:miss}
There are $26$ alternatives, a table of least denominator $16$, and a conjunction $C$ of six disjoint binary winner statements for which
\[
   \max_{\mu\in\FF(p)}\mu(C)=
   \max_{\nu\in\D_{16}(p)}\nu(C)=\frac{8}{16},\qquad
   \max_{g\in\GG(p)}g(C)=\frac{7}{16}.
\]
\end{prop}

\begin{proof}
Use seven disjoint layers of alternatives in the following sequence. The middle layer records a color and an index $j$. Each side of this layer will force a different set of paths to have small mass.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Layer & Names & First name selected in this layer\\
\midrule
1 & $a,b$ & input color $c$\\
2 & $X_1,X_2,X_3$ & $X_i$\\
3 & $Y_1,Y_2,Y_3,Y_4$ & $Y_j$\\
4 & $A_1,\ldots,A_4,B_1,\ldots,B_4$ & $A_j$ or $B_j$\\
5 & $Z_1,Z_2,Z_3,Z_4$ & $Z_j$\\
6 & $W_1,W_2,W_3$ & $W_k$\\
7 & $a',b'$ & output color $c'$\\
\bottomrule
\end{tabular}
\end{center}

A list of seven selected names specifies a complete ranking by the following rule. Delete the selected name of layer one. At each subsequent step delete the selected name of the next layer, then delete all names left in the previous layer in the displayed order. Finish the last layer in the same way. These deletions run from best to worst. The selected names are exactly the seven layer winners.

The event $C$ requires $a$ above $b$, $a'$ above $b'$, and $A_j$ above $B_j$ for all four indices. Measure probabilities in units of $1/16$. The reference population consists of one person of each color for each of the following eight triples $(i,j,k)$, shown by columns.
\[
\begin{array}{c|cc|cc|cc|cc}
 i&1&1&1&2&2&3&3&3\\
 j&1&1&2&2&3&3&4&4\\
 k&1&2&1&1&3&3&2&3
\end{array}
\]
An $A$ person selects $a,A_j,a'$ in the three color layers. A $B$ person selects $b,B_j,b'$. All other selections are as in the table of names. In the reference population the eight $A$ people pass and the eight $B$ people fail.

\paragraph{What the separate reports force.}
For consecutive layers $D,F$, every matching law gives the same joint distribution of their winners. In the reference population the winner $v$ in $D$ precedes the winner $w$ in $F$, who precedes every other member of $D$. Thus $w$ wins $(D\setminus\{v\})\cup F$ exactly for this pair of winners $(v,w)$. The reference population always chooses from $D$ on the single menu $D\cup F$. The report for that menu forces the same property almost surely under any matching law. So the same mixed-menu win for $w$ implies that the two layer winners were $v,w$. These lower bounds on the cell probabilities already sum to one, proving equality in each cell.

Only the eight units with input $a$ can pass. A passing ranking has output $a'$ and a middle winner among the $A_j$, since a middle winner $B_j$ would stand above $A_j$. Each of these three conditions has mass eight. Thus at a value of eight, the three events coincide almost surely with $C$, and the colors match across all three layers. The adjacent reports also force the same index $j$ at $Y$, the middle winner and $Z$.

For either color in the reference population, let $D$ and $D'$ count the pairs $(i,j)$ and $(k,j)$, respectively, with columns indexed by $j$. Exchanging columns $1,2$ and columns $3,4$ turns $D$ into $D'$.
\[
       D=\begin{pmatrix}
             2&\color{teal}1&0&0\\
             0&\color{teal}1&\color{teal}1&0\\
             0&0&\color{teal}1&2
          \end{pmatrix},\qquad
       D'=\begin{pmatrix}
             \color{earth}1&2&0&0\\
             \color{earth}1&0&0&\color{earth}1\\
             0&0&2&\color{earth}1
          \end{pmatrix}.
\]
At any optimum, the first and last transitions fix the row sums of each table at $(3,2,3)$ in each color. The two transitions through the middle fix column totals $(2,2,2,2)$. The $X,Y$ and $Z,W$ reports force the zeros, since the two colors together have tables $2D$ and $2D'$. The margins now force all entries, starting with the two columns in each matrix having just one nonzero entry. Thus paths through $j=2,3$ belong to a unit cell of the first matrix, and those through $j=1,4$ belong to a unit cell of the second. Every full ranking consequently has mass at most one unit at an optimum.

\paragraph{Why the first greedy choice is too large.}
Every positive deletion edge initially has load at least two units. Indeed, the first deletion depends only on the first winner. A move to the next layer and the subsequent clearing of the current layer depend only on the two adjacent winners. Finishing the last layer depends only on its winner. Every positive adjacent cell has at least two units. This follows from the displayed counts, doubling $D$ for the transition from $X$ to $Y$ and its permuted version for $Z$ to $W$. Hence the first greedy step places at least two units on a single ranking. It cannot belong to any optimum. All greedy values are integral in these units, giving an upper bound of seven. The denominator $16$ is least since $X_1$ wins $\{b,X_1,X_2,X_3\}$ with probability $3/16$.

To attain seven, take the following five $A$ paths from the reference population, in order.
\[
\begin{array}{c|ccccc}
(i,j,k)&(1,1,1)&(1,2,1)&(2,3,3)&(3,4,3)&(3,4,2)\\
\text{units removed}&2&1&2&1&1
\end{array}
\]
For a direct check, subtract the indicated amounts from each of the six consecutive cell tables. Each transition begins by selecting the next winner while the current layer lacks just its own winner. The corresponding edge distinguishes that cell. Each clearing edge carries the sum of the residual counts of the cells using it. The initial and final deletions likewise carry sums over cells of the first and last transitions. These identities persist because each subtraction reduces precisely the cells and edges on the chosen path. Hence the bottleneck is the least current count among the six cells. For the first path these counts are $(3,4,2,2,2,3)$, giving two. Repeating gives $1,2,1,1$. Any greedy completion now gives the claimed value.
\end{proof}

\section{Relation to earlier work and scope}\label{sec:prior}
\paragraph{Identification and optimization.}
Nonuniqueness of a ranking law from all its menu shares has a long history \cite{barbera,fishburn,turansick}. With two pairs ordered as in Section~1, Fishburn's example \cite[Example~1]{turansick} gives the uniform laws on $\{00,11\}$ and $\{01,10\}$. Each pair splits evenly, so any fitting law gives equal mass to complementary strings. Every such law is a mixture of those two empirical fits. More generally, two equally likely rankings that place the same blocks one above the next can exchange their orders inside any set of blocks without changing a menu share \cite[Section~5]{manzini}. See McFadden \cite{mcfadden} for a synthesis of revealed stochastic preference on general menu collections. Geometric restrictions can restore identification. If the alternatives are known points in the plane and rankings come from projection onto a random direction without ties, pairs and triples suffice to recover the ranking law \cite{planar}. In the Plackett--Luce ranking model \cite{plackett}, full-menu shares give the normalized weights. Applying the Luce rule \cite{luce} conditionally at each successive deletion then determines the ranking law. Luce shares alone allow disjointly supported laws. For $n\ge4$, uniform even and uniform odd permutations both give each item in a menu $M$ a share of $1/|M|$ \cite[Theorem~4]{broder}. See also Franchi and Vsemirnov \cite{franchi} on min-wise independent groups. The parity example also appears in work on linked choices in agent logs \cite[p.~116]{saklad}.

A ranking law admits an ordered decomposition exactly when its support is \emph{edge decomposable} in the sense of Chambers and Turansick \cite[Definitions~4.1--4.2 and Proposition~4.1]{chambers}. Each selected path must have an edge used by no later path. Conversely, such an edge makes the residual bottleneck equal to the prescribed mass of the path. The extreme point of Caradonna and Turansick in Section~1 is supported on the eight rankings of \cite[Example~4.1]{chambers}, none of which has an edge of its own.\footnote{In arXiv v3 of \cite{chambers}, we read the third ranking as ending in $a\succ b$, as required by equations (5) and (7).} Edge decomposable supports include the single-crossing model of Apesteguia, Ballester and Lu \cite{scrum}. As in Chambers and Turansick \cite[Proposition~4.4]{chambers}, order the support so that each pairwise preference changes at most once. Whenever at least two rankings remain, a comparison on which the first two differ singles out the first. The edge on that ranking which deletes the preferred item while the other remains is used by no later ranking. Repeat on the remaining list. Both distances in Theorem~\ref{thm:main} are therefore zero for a law with single-crossing support.

For the specific table with uniform winners in every menu, Takei, Itoh and Shinozaki \cite{takei} study optimal families of distinct min-wise independent permutations. Chierichetti, Kumar and Tomkins \cite[Theorem~1]{light} approximate the winner distributions on all menus by sampling a multiset of rankings. We allow repetitions and match an arbitrary rationalizable table on the grid exactly. The loss concerns joint predictions. Nunley \cite{nunley} studies how many names must be observed together to predict a policy that can adapt to earlier answers. For $n\ge2$ names and $q$ equally weighted ballots, winner shares on menus of size at most $\min(n,2+\lfloor\log_2 q\rfloor)$ determine all winner shares, and this cutoff is sharp \cite[Theorem~14]{nunley}. Chambers, Masatlioglu and Turansick \cite{correlated} consider rationalization of an observed joint choice rule. Here the input consists solely of separate winner probabilities.

\paragraph{Matching and transport.}
In Theorem~\ref{thm:round}, put the $q$ symbols of each round in one part of a hypergraph. An accepted profile is a hyperedge. The $2q$ profiles are pairwise intersecting. Giving each weight $1/2$ covers each symbol exactly once, while an integral matching uses at most one profile. This is the standard distinction between fractional and integral matching \cite{furedi,chan}. At $q=2$ the hypergraph is a truncated Fano plane. Labeling the favorite of $\infty$ by zero in each round gives the profiles $000,011,101,110$, the four-outcome example of pairwise independence due to Bernstein \cite[pp.~52--53]{bernstein}. Chang, Liao and Lien \cite[Example~2]{rendezvous} use the same four profiles for channel rendezvous. The contribution of the ranking construction is that adding all the other menu reports preserves this obstruction. Related failures of deterministic transport under fixed marginals appear in multimarginal optimal transport. Friesecke \cite{friesecke} treats symmetric pair costs. Our event depends on the joint profile.

\paragraph{Flow decomposition.}
The minimum flow decomposition problem asks for few paths. On an acyclic graph, the decompositions obtained by subtracting full bottlenecks in any order are the \emph{saturating} solutions of Vatinlen et al.\ \cite[\S2.4]{vatinlen}. They also study the heuristic that always takes a widest path \cite[\S4.1.2]{vatinlen}. See also C\'aceres et al.\ \cite{width}. For doubly stochastic matrices Brualdi \cite[pp.~197--198]{brualdi} asked whether Birkhoff's algorithm with a free choice at each step gives every extreme representation. Dufoss\'e et al.\ \cite[Lemma~1]{dkpu} showed that it does not. Here the objective is the probability of an event. Young \cite{young} gave an acyclic network where no order of forward augmentations at full bottlenecks attains maximum flow. For a ranking example one must also allow paths that fail the conjunction, since these can change the bottlenecks of paths that pass. Proposition~\ref{prop:miss} rules out even this possibility of attaining the optimum. It gives one separation, without determining the worst ratio on conjunctions.

The networks in Theorem~\ref{thm:conjunction} use classical max-flow theory \cite{ford,algorithm,elias}. Translating the formulas of Zheng, Ma and Kingsford \cite[\S2.4.1]{zheng} to our notation gives $\min Q=q-U$ by Diff-Flow and $\max Q=L$ by Split-Flow. Cutting at the first forbidden edge counts each failure once, even if a person fails several tests. The graph and the complete table can both be exponential in $n$. Our bounds concern exact shares on all menus. The equality criterion requires exact unit loads, and the worst-case guarantee $1/q$ tends to zero as $q$ grows. For $q$-person fits, allowing errors strictly below $1/q$ in every share changes nothing, since both tables lie on the grid. We make no claim about statistical recovery from noisy or incomplete data, or the cost of finding the best path order.

\paragraph{Formal verification.}
The Lean proofs establish Theorem~\ref{thm:main}, the guarantee for each nonnegative payoff and comparison law in Corollary~\ref{cor:payoff}, and the size, uniformity and signed uniqueness claims of Theorem~\ref{thm:size}. They verify the linked-event maxima in Theorem~\ref{thm:round}, the minimum of six alternatives at $q=2$, the strict $18q$ bound of Theorem~\ref{thm:linear}, empirical attainment in Theorem~\ref{thm:conjunction}, and the least denominator and both optima of Proposition~\ref{prop:miss}. Lemma~\ref{lem:flow} and \eqref{eq:inclusions} combine verified parts.

The written arguments pass to a maximizing law and the additive bound in Corollary~\ref{cor:payoff}, infer extremality in Theorem~\ref{thm:size}, establish the least denominators in Theorems~\ref{thm:round} and~\ref{thm:linear}, and identify the endpoints in Theorem~\ref{thm:conjunction} with the displayed flow formulas. The opening example, the minimax interpretation and the remarks on other networks and binary questions rest on them too.

For ranking laws and uniform sampling from finite sets we use the formalization accompanying \cite{saklad}. Ramos, Hulak and de Queiroz \cite{ramos} formalized the finite random utility representation by successively subtracting paths at their bottlenecks. Earlier treatments of max-flow min-cut include CLRS-Lean \cite[Theorem~24.6]{clrs} and the formalization reported by Wong \cite{wong}. Barish \cite{barish} allows parallel arcs, a feature we also use when redirecting forbidden edges to a common sink.

\paragraph{Research and writing disclosure.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the literature search, formulation of the results, proofs, examples, Lean formalization, computational checks and drafting of this paper.

\begingroup
\small
\raggedright
\setlength{\bibsep}{2.5pt}
\interlinepenalty=10000

\endgroup
\end{document}